\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Binary Goldbach Asymptotic from One-Sided Bounds for Increasing Prime Pairs},
  pdfauthor={Yueer Yang},pdfsubject={A conditional theorem in analytic number theory},
  pdfkeywords={Goldbach conjecture, prime pairs, singular series}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{definition}
\newtheorem{hypothesis}{Hypothesis}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\Cg}{\mathfrak C}
\newcommand{\T}{\mathcal T}
\newcommand{\R}{\mathcal R}
\newcommand{\E}{\mathcal E}
\newcommand{\one}{\mathbf 1}
\newcommand{\UH}{\mathrm{UH}_{+}}
\newcommand{\e}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\lcm}{lcm}
\title[Binary Goldbach from one-sided prime-pair bounds]{The Binary Goldbach Asymptotic from One-Sided Bounds for Increasing Prime Pairs}
\author{Yueer Yang}
\address{Department of Mathematics, University of Maryland, College Park, William E. Kirwan Hall, 4176 Campus Drive, College Park, MD 20742-4015, USA}
\date{December 24, 2026}
\begin{document}
\begin{abstract}
We derive the Hardy--Littlewood asymptotic for the number of ordered representations of an even integer as a sum of two primes from a restricted, one-sided uniformity hypothesis for two increasing affine forms. The hypothesis requires an upper estimate with an error one logarithmic order smaller than the predicted main term. The connection is obtained by averaging over factorizations of a reflected integer, approximating one prime weight by a truncated Ramanujan expansion, and taking a second moment in the longer factor. The resulting two forms have positive, comparable, distinct slopes. A restriction at small primes gives an additional saving in their averaged singular series. In particular, a lower estimate for these prime pairs is unnecessary.
\end{abstract}
\maketitle

\section{Introduction}

For even \(N\), let
\[
 R(N)=\#\{(p,q): p,q\text{ prime},\ p+q=N\},
 \qquad
 \Sg(N)=\prod_{\ell\mid N}\frac{\ell}{\ell-1}
 \prod_{\ell\nmid N}\frac{\ell(\ell-2)}{(\ell-1)^2},
\]
where products indexed by \(\ell\) are over primes. The Hardy--Littlewood prediction \cite{HL} is \(R(N)\sim \Sg(N)N/(\log N)^2\); the convention here is to count ordered pairs. The general Bateman--Horn prediction \cite{BH} concerns simultaneous prime values of polynomials. Uniformity when the polynomials vary with the counting interval is formulated, for example, in Martin's Hypothesis UH \cite[Eq.~(1.6)]{Martin}.

Our input is a particular upper-side restriction of that uniformity hypothesis. For two integral linear forms \(F_1,F_2\), let \(\nu_\ell(F_1,F_2)\) be the number of roots of their product modulo \(\ell\), and write
\[
 \Cg(F_1,F_2)=
 \prod_\ell\frac{1-\nu_\ell(F_1,F_2)/\ell}{(1-1/\ell)^2}.
\]
Admissibility means \(\nu_\ell<\ell\) for each prime \(\ell\); a form is primitive if its two coefficients are relatively prime.

\begin{hypothesis}[\(\UH\)]\label{hyp:uh}
Let \(h\) be a positive integer and \(F_i(n)=a_i n+b_i\), \(i=1,2\), be admissible primitive integer linear forms with positive slopes and intercepts. Suppose
\[
  \tfrac12<a_1/a_2<2,\qquad a_1\ne a_2,\qquad
  a_1b_2-a_2b_1\ne0.
\]
Assume that both forms take values in a common interval \([B,4B]\), \(B\ge2\), throughout \(0\le n\le h\), and that every coefficient of \(F_1F_2\) has absolute value at most \(h^4\). Then, uniformly in these data as \(h\to\infty\),
\begin{equation}\label{eq:uh}
 \begin{split}
 \#\{1\le n\le h: F_1(n),F_2(n)\text{ prime}\}
 &\le \Cg(F_1,F_2)\int_0^h
       \frac{\dd u}{\log F_1(u)\log F_2(u)}\\
 &\quad+O\left(\frac{\Cg(F_1,F_2)h}{(\log h)^3}+1\right).
 \end{split}
\end{equation}
\end{hypothesis}

In particular the implied constant in \eqref{eq:uh} is independent of the coefficients. The hypothesis is applied below to two forms with positive slopes, rather than to the complementary pair \(q,N-q\).

\begin{theorem}\label{thm:main}
Assume Hypothesis \(\UH\). Then, as \(N\to\infty\) through the even integers, for any fixed \(0<u<v<1\),
\[
 \#\{(p,q):p+q=N,\ p,q\text{ prime},\ uN<p<vN\}
 \sim \frac{\Sg(N)(v-u)N}{(\log N)^2}.
\]
Moreover,
\[
 R(N)\sim\frac{\Sg(N)N}{(\log N)^2}.
\]
In particular, every sufficiently large even integer is a sum of two primes.
\end{theorem}

The connection in Theorem~\ref{thm:main} is between an additive constraint and an upper bound for forms sharing a multiplicative variable. Its essential ingredients are the divisor identity, the reversal of the longer factor in the reflected forms, and the positive second moment. The latter is what permits the sole prime-pair input to be one-sided.

\section{Notation and classical estimates}

Throughout the proof \(N\) is even, \(L=\log N\), \(\sigma=\Sg(N)\), and \(I=(uN,vN)\) with \(0<u<v<1\) fixed. We first impose \((1-u)/(1-v)\le2\). The general interior interval is a finite union of intervals with this property, up to boundary points. Use \(|I|=(v-u)N\) and \(U=\sigma|I|\). All constants may depend on the fixed endpoints. Mertens' estimates give \(1\ll\sigma\ll\log L\). Define
\[
 \theta(n)=\one_{\{n\text{ prime}\}}\log n.
\]
The usual von Mangoldt function is denoted by \(\Lambda\); \(\mu,\varphi,\tau,\omega\) denote the M\"obius function, Euler's totient, the divisor function and the number of distinct prime factors. All unspecified integer variables in sums are positive.

For \(m\ge1\), let \(\Delta(y;m)\) be the maximum, over intervals \(J\subset[1,y]\) and reduced residue classes \(a\bmod m\), of
\[
 \left|\sum_{\substack{n\in J\\n\equiv a\bmod m}}\theta(n)
       -\frac{|J|}{\varphi(m)}\right|.
\]
For every fixed \(A,C,\xi>0\), maximal Bombieri--Vinogradov in the form
\begin{equation}\label{eq:bv}
 \sum_{m\le y^{1/2-\xi}}\tau(m)^C\Delta(y;m)
 \ll_{A,C,\xi}y(\log y)^{-A}
\end{equation}
will be used \cite[Theorem 17 and Exercises 20, 23]{TaoBV}. The unweighted maximal theorem allows arbitrary logarithmic savings; the trivial progression bound \(\Delta(y;m)\ll y(\log y)^2/m\), Cauchy--Schwarz, and \(\sum_{m\le y}\tau(m)^{2C}/m\ll_C(\log y)^{O_C(1)}\) give the weighted version. The difference between \(\Lambda\) and \(\theta\) contributes at most \(y^{1/2+o(1)}\) for each modulus, harmless in this fixed power range. We also use
\begin{equation}\label{eq:harmonic}
 \sum_{j<Y}\frac{\Lambda(j)}j=\log Y-\gamma+
 O_A((\log Y)^{-A}),
\end{equation}
where \(\gamma\) is Euler's constant. This follows by partial summation from the prime number theorem with its classical remainder; the constant follows from the Laurent expansion of \(-\zeta'(1+z)/\zeta(1+z)\) at \(z=0\).

For clarity, the upper-bound sieve estimate used below is a standard consequence of the dimension-one and dimension-two upper sieves \cite{TaoSieve}. On an interval of length \(M'\le M\), exclude \(\nu_\ell\le2\) residue classes modulo each prime \(\ell\le z\), with \(\nu_\ell<\ell\). For \(2\le z\le M^{1/100}\), the number remaining is
\begin{equation}\label{eq:sieve}
 \ll M'\prod_{\ell\le z}(1-\nu_\ell/\ell)+M^{1/3+o(1)}.
\end{equation}
The counting remainder for a squarefree modulus \(m\) is at most \(2^{\omega(m)}\), and the upper sieve with level \(M^{1/3}\) has a bounded main-term multiplier; summing these remainders gives \eqref{eq:sieve}. If an excluded set covers every class for a prime, the sifted count is zero. We use the same estimate in progression parameters.

\section{A divisor-averaged identity}

Fix
\[
 a=\tfrac1{10},\qquad b=\tfrac18,\qquad
 \beta=\tfrac23,\qquad T_0=N^\beta.
\]
For \(t\le T_0\) put
\[
 F_t=\frac1U\sum_{tq\in I}\theta(q)\theta(N-tq),
 \qquad c(t)=\prod_{\substack{\ell\mid t\\\ell>2}}
             \frac{\ell-1}{\ell-2},
 \qquad A_t=\frac{\one_{(t,N)=1}c(t)}{t}.
\]
It suffices first to show \(F_1\to1\).

\begin{lemma}\label{lem:divisor}
For every fixed \(A>0\),
\begin{equation}\label{eq:divavg}
 \sum_{k\le N^b}\left|
 \sum_{\substack{t\le T_0\\ k\mid t}}(F_t-A_t)
 \right|\ll_A L^{-A}.
\end{equation}
\end{lemma}

\begin{proof}
When \((t,N)>1\), a prime divisor of \((t,N)\) divides \(N-tq\), but is at most \(t\le T_0=o(N)\). Hence \(F_t=A_t=0\) for large \(N\), and we may take \((k,N)=1\).

Temporarily use \(\Lambda(q)\) in place of \(\theta(q)\). The total normalized error in \eqref{eq:divavg}, summed over \(k\), is at most
\[
 N^{o(1)}\!\!\sum_{\substack{q\ge uN^{1-\beta}\\
                           q=\ell^j,\ j\ge2}}\frac1q
 \ll N^{-(1-\beta)/2+o(1)}.
\]
A fixed \(q\) occurs for \(O(N/q)\) values of \(t\), and the multiplicity in \(k\) is at most \(\tau(t)=N^{o(1)}\). For \(p\in N-I\) prime with \(p\equiv N\bmod k\), put \(m=(N-p)/k\). The identity \(\sum_{j\mid m}\Lambda(j)=\log m\) gives
\begin{equation}\label{eq:identity}
 \sum_{\substack{s\mid m\\ks\le T_0}}\Lambda(m/s)
 =\log m-\sum_{\substack{j\mid m\\ j<(N-p)/T_0}}\Lambda(j).
\end{equation}
Use \eqref{eq:bv} for the first term with modulus \(k\) (and partial summation), and for the second with modulus \(kj\) and the additional upper endpoint \(p<N-jT_0\). The largest modulus is at most \(N^{1+b-\beta}=N^{11/24}\). Terms with \((j,N)>1\) cannot occur, since then \(p\) would equal a prime at most \(kj=o(N)\). Repetition of a modulus costs at most a divisor weight and logarithms, so the sum of absolute errors over \(k\), divided by \(U\), is \(O_A(L^{-A})\). The main term is
\begin{equation}\label{eq:mainintegral}
 \frac1{U\varphi(k)}\int_{N-I}
 \left(\log\frac{N-y}{k}
  -\sum_{\substack{j<(N-y)/T_0\\(j,N)=1}}
      \frac{\Lambda(j)\varphi(k)}{\varphi(kj)}
 \right)\dd y.
\end{equation}
Define
\[
 C_1(N)=\sum_{\ell\mid N}\frac{\log\ell}{\ell-1},
 \qquad
 C_2(N,k)=\sum_{\ell\nmid Nk}\frac{\log\ell}{(\ell-1)^2}.
\]
For \(j=\ell^i\), the ratio \(\varphi(k)/\varphi(kj)\) equals \(1/j\) when \(\ell\mid k\), and equals \(\ell/((\ell-1)j)\) otherwise. Relative to \eqref{eq:harmonic}, the primes dividing \(N\) are removed and the remaining primes not dividing \(k\) contribute an extra \(\log\ell/(\ell-1)^2\) upon summing their powers. The cutoff \(Y=(N-y)/T_0\gg N^{1-\beta}\) introduces only a power-saving error in these adjustments: split the primes at \(\sqrt Y\), use the geometric tail for smaller primes, and use \(\omega(N)\ll L\) for the removed primes above \(\sqrt Y\). Consequently the bracket in \eqref{eq:mainintegral} equals
\[
 \log(T_0/k)+\gamma+C_1(N)-C_2(N,k)+O_A(L^{-A}).
\]

We compare with the baseline. For \(\Re z>0\), its Dirichlet series is
\[
 \begin{split}
 \sum_{s\ge1}A_{ks}s^{-z}
  &=\frac{c(k)}k\zeta(1+z)H_k(z),\\
 H_k(z)&=
 \prod_{\ell\mid N}(1-\ell^{-1-z})
 \prod_{\ell\nmid Nk}\left(1+\frac{\ell^{-1-z}}{\ell-2}\right).
 \end{split}
\]
Direct multiplication at zero gives
\[
 \frac{c(k)}k H_k(0)=\frac1{\sigma\varphi(k)},
 \qquad
 \frac{H'_k(0)}{H_k(0)}=C_1(N)-C_2(N,k).
\]
Writing \(H_k(z)=\sum_{d\ge1}h_k(d)d^{-z}\), we have the uniform bound
\[
 \sum_{d\ge1}|h_k(d)|d^{1/4}
 \ll \prod_{\ell\mid N}(1+\ell^{-3/4})=N^{o(1)}.
\]
The product away from \(N\) converges absolutely; the last estimate follows by splitting the prime divisors at \(L\). Convolving with the ordinary harmonic sum up to \(T_0/k\) therefore gives
\[
 \sum_{\substack{t\le T_0\\k\mid t}} A_t
 =
 \frac{\log(T_0/k)+\gamma+C_1(N)-C_2(N,k)}
      {\sigma\varphi(k)}
 +\frac{c(k)}k N^{-(\beta-b)/8+o(1)}.
\]
The error follows from the \(1/4\)-moment, allowing a logarithmic factor in estimating its tail. These are precisely the main terms of \eqref{eq:mainintegral}. Finally, \(\sum_{k\le N^b}1/\varphi(k)\ll L\) and \(c(k)\ll(\log L)^{O(1)}\), so summation proves the lemma.
\end{proof}

\section{Isolation of the binary term}

Let \(f\) be a fixed smooth compactly supported function on \(\mathbb R\), equal to one on \([0,a]\) and zero on \([b,\infty)\), and put
\[
 w(t)=\sum_{k\mid t}\mu(k)f(\log k/L).
\]
Then \(w(1)=1\) and \(w(t)=0\) for \(2\le t\le N^a\). Multiplying the inner sums of \eqref{eq:divavg} by \(\mu(k)f(\log k/L)\) yields
\begin{equation}\label{eq:weighted}
 1-F_1=\sum_{N^a<t\le T_0}w(t)(F_t-A_t)+O_A(L^{-A}).
\end{equation}
The sieve \eqref{eq:sieve}, for \(q,N-tq\) with \(M=N/t\) and \(z=M^{1/100}\), gives
\begin{equation}\label{eq:upper}
 F_t\ll c(t)/t\qquad ((t,N)=1).
\end{equation}
There is one excluded class at primes dividing \(Nt\), and two elsewhere. The product is \(\ll \sigma c(t)/(\log z)^2\), the logarithmic weights are \(O(L^2)\), and both prime arguments exceed \(z\). The power-saving sieve remainder is absorbed.

Write \(P^-(t)\) for the least prime factor, with \(P^-(1)=\infty\). For \(0<\delta<a/10\) we claim
\begin{equation}\label{eq:smallfactors}
 \sum_{t\le T_0}\frac{|w(t)|c(t)}t\ll_f1,\qquad
 \sum_{\substack{t\le T_0\\P^-(t)\le N^\delta}}
       \frac{|w(t)|c(t)}t\ll_f\delta .
\end{equation}
Use the Fourier convention \(f(y)=\int\widehat f(z)e^{izy}\dd z\). Fourier inversion gives
\[
 |w(t)|\le \int_{\mathbb R}|\widehat f(z)|
     \prod_{\ell\mid t}\min(2,|z|\log\ell/L)\dd z .
\]
Extending the sum to all integers supported on primes at most \(N\), the corresponding weighted product is
\[
 \prod_{\ell\le N}\left(
   1+\frac{c(\ell)}{\ell-1}\min(2,|z|\log\ell/L)\right)
 \ll (1+|z|)^{C_0}
\]
for an absolute \(C_0\). To see this for \(|z|\le L\), split at \(N^{1/(1+|z|)}\), using \(\sum_{\ell\le y}\log\ell/\ell\ll\log y\) below and the Mertens prime sum above it. For \(|z|>L\) the bound follows directly from \(\prod_{\ell\le N}(1+O(1/\ell))\ll L^{C_0}\). Marking a prime \(\ell\le N^\delta\) contributes the additional factor \(O(|z|\delta)\) by the same weighted prime sum. Rapid decay of \(\widehat f\) proves \eqref{eq:smallfactors}.

Retain
\[
 \T=\{N^a<t\le T_0:(t,N)=1,\ P^-(t)>N^\delta\}.
\]
On this set \(|w(t)|\le 2^{1/\delta}\|f\|_\infty\) and \(c(t)=1+O_\delta(N^{-\delta})\). Equations \eqref{eq:weighted}--\eqref{eq:smallfactors} imply
\begin{equation}\label{eq:isolate}
 1-F_1=\sum_{t\in\T}w(t)(F_t-1/t)+O_f(\delta)+o_\delta(1).
\end{equation}
Fix \(0<\e<1/50\) and remove the band \(|\log t/L-1/2|\le\e\). Each dyadic interval of scale \(T\ge N^a/2\) contains \(O_\delta(T/L)\) elements of \(\T\), by the one-dimensional instance of \eqref{eq:sieve}, with \(z=N^{\delta/100}\). The removed band is covered by \(O(\e L+1)\) such intervals, so by \eqref{eq:upper} its contribution to \eqref{eq:isolate} is \(O_{\delta,f}(\e+1/L)\). Denote the retained set by \(\T'\).

\section{An approximation to the reflected prime weight}

Put \(Z=\log L\), \(W=\prod_{\ell\le Z}\ell\), so \(W\le L^2\) for sufficiently large \(N\). Choose \(0<d_0<\min(\delta,\e)/100\) and \(D=N^{d_0}\). For the Ramanujan sum \(c_d(n)=\sum_{a\bmod d,\ (a,d)=1}e^{2\pi i an/d}\), define
\begin{equation}\label{eq:approx}
 B(n)=\frac W{\varphi(W)}\one_{(n,W)=1}
        \sum_{\substack{d\le D\\(d,W)=1}}
             \frac{\mu(d)c_d(n)}{\varphi(d)},\qquad
 E(n)=\theta(n)-B(n).
\end{equation}
For a prime \(\ell\), set
\[
 K_\ell(n)=\frac{-c_\ell(n)}{\ell-1}
           =\frac{1-\ell\one_{\ell\mid n}}{\ell-1},
 \qquad
 g_\ell(m)=\frac{\ell\one_{\ell\mid m}-1}{(\ell-1)^2}.
\]
For squarefree \(d\), the summand in \eqref{eq:approx} is \(\prod_{\ell\mid d}K_\ell(n)\); its absolute value is at most one. A tail estimate used repeatedly is
\begin{equation}\label{eq:tail}
 \sum_{d>D}\mu^2(d)\prod_{\ell\mid d}|g_\ell(m)|
 \le D^{-1/2}\prod_\ell(1+\sqrt\ell\,|g_\ell(m)|)
 \le D^{-1/2}N^{o(1)}
\end{equation}
uniformly for integers \(0<|m|\le N^3\). Outside the prime divisors of \(m\), the product converges absolutely; at its prime divisors the factors are \(1+O(\ell^{-1/2})\). Splitting at \(L\), the logarithm of their product is \(o(L)\). We will also use this argument with additional prime divisors of integers of size \(N^{O(1)}\), and with powers \(1/4\) for one-index tails in two-index expansions.

\begin{lemma}\label{lem:approx}
Uniformly for \(t\in\T\) and every fixed \(A>0\),
\begin{equation}\label{eq:approxmain}
 \sum_{tq\in I}\theta(q)B(N-tq)
 =\frac{\sigma|I|}{t}+O_A((N/t)L^{-A}).
\end{equation}
\end{lemma}

\begin{proof}
For each squarefree \(d\) in \eqref{eq:approx}, expand by \(q\bmod Wd\). Write \(Q=N/t\ge N^{1/3}\), so all the prime arguments \(q\asymp Q\) exceed the modulus. The moduli \(Wd\le L^2D\) are below \(Q^{1/2-\xi}\) for some fixed \(\xi>0\). For squarefree \(d\), \(\sum_{a\bmod d}|c_d(a)|/\varphi(d)=2^{\omega(d)}\). If a prime of \(d\) divides \(t\), it is coprime to \(N\) and its factor \(K_\ell(N-tq)=1/(\ell-1)\) is constant; the sum of absolute factors over that prime is \(\ell/(\ell-1)\le2\). Thus the error in using the uniform distribution among reduced classes is bounded by a fixed logarithmic power times \(\sum_{d\le D}\tau(d)\Delta(2Q;Wd)\), and is \(O_A(QL^{-A})\) by \eqref{eq:bv}.

At \(\ell\mid W\) we have \(\ell\nmid t\). Averaging \(\ell/(\ell-1)\one_{\ell\nmid N-tq}\) over units \(q\) gives the corresponding factor of \(\sigma\). At \(\ell\nmid W\) and \(\ell\nmid t\), averaging \(K_\ell(N-tq)\) over units gives \(g_\ell(N)\). At \(\ell\mid t\) the average is \(1/(\ell-1)\); every such prime exceeds \(N^\delta\). Completing the truncated sum to its Euler product via \eqref{eq:tail}, with these exceptional factors included, costs \(O(QD^{-1/2}N^{o(1)})\). The resulting product equals \(\sigma\) up to a relative factor \(1+O_\delta(N^{-\delta})\), since the exceptional factors replace \(1+g_\ell(N)\) and there are at most \(1/\delta\) of them. This proves \eqref{eq:approxmain}.
\end{proof}

By \eqref{eq:isolate}, \eqref{eq:smallfactors}, and Lemma~\ref{lem:approx}, it is enough to prove
\begin{equation}\label{eq:target}
 \sum_{t\in\T'}w(t)\sum_{tq\in I}\theta(q)E(N-tq)
 =o_{\delta,\e}(\sigma N).
\end{equation}

\section{Correlations in the longer variable}

Partition \(\T'\) into dyadic blocks according to \(t\), truncated at the endpoints. In blocks below the removed band let \(r=t,x=q\); in blocks above it let \(r=q,x=t\). The scales \(R,X\) of \(r,x\) are chosen with \(RX=N\). Up to constants depending on \(I\),
\begin{equation}\label{eq:scales}
 N^a\ll R\ll N^{1/2-\e},\qquad X\gg N^{1/2+\e}.
\end{equation}
Primes \(q\mid N\) may be omitted: there are \(O(1)\) such primes since \(q\gg N^{1-\beta}\), and \(\theta(N-tq)=0\) for them, as the latter argument is of order \(N\) while \(q\ll N^{1-a}\). Since \(|B(n)|,|E(n)|\ll N^{d_0+o(1)}\) for \(n\asymp N\), their total contribution to \eqref{eq:target} is \(O(N^{\beta+d_0+o(1)})=o(N)\).

The short-factor set \(\R\) consists of integers \(r\asymp R\) with \(P^-(r)>N^\delta\), \((r,N)=1\), inheriting the prime or multiplier constraint of the block. The sieve gives \(|\R|\ll_\delta H\), where \(H=R/L\). We may split the short range into a bounded number of subintervals so that two distinct members have ratio strictly between \(1/2\) and \(2\). Each subblock is treated separately. For \(r\in\R\), let \(I_r\) be the real interval defined by \(rx\in I\) and the long-variable block restrictions, so \(x\asymp X\). All further prime and roughness restrictions on \(x\) will be carried by a long-variable weight.

For \(r\ne s\) in \(\R\), put \(Y=|I_r\cap I_s|\). For an empty intersection, its length and all starred sums are zero. Otherwise a starred sum is over integers \(x\in I_r\cap I_s\) with \((x,W)=1\). Define
\[
 J_{rs}=\prod_\ell\frac{1-\nu_\ell/\ell}{(1-1/\ell)^2},
\]
where \(\nu_\ell\) counts the roots of \(N-rx\) and \(N-sx\) modulo \(\ell\), with \(x=0\) adjoined to the forbidden set if \(\ell\le Z\). The exceptional primes in this product divide \(WNrs(r-s)\). The other factors equal \(1+O(\ell^{-2})\), hence \(J_{rs}\ll L^{C_1'}\) for some absolute \(C_1'\). The product is interpreted as zero if a forbidden set covers every residue class.

Let
\[
 \E(r)=L^{10}
 \sum_{\substack{d\le D\\(d,W)=1}}\tau(d)\Delta(2N;rWd).
\]
The bound \(rWD\ll N^{1/2-\e/2}\) and \eqref{eq:bv} imply
\begin{equation}\label{eq:errsum}
 \sum_{r\in\R}\E(r)\ll_A NL^{-A},
\end{equation}
as the multiplicity of a modulus \(rWd\) is bounded by its divisor function.

\begin{lemma}\label{lem:mixed}
For some \(\kappa>0\) depending only on the fixed parameters, uniformly for distinct \(r,s\in\R\),
\begin{align}
 \sum{}^*\theta(N-rx)B(N-sx)
   &=YJ_{rs}+O(XN^{-\kappa}+\E(r)),\label{eq:mixed}\\
 \sum{}^* B(N-rx)B(N-sx)
   &=YJ_{rs}+O(XN^{-\kappa}).\label{eq:bb}
\end{align}
\end{lemma}

\begin{proof}
For \eqref{eq:mixed}, expand \(B\) and put the prime variable \(N-rx\) in progressions modulo \(rWd\). For each \(x\bmod Wd\), the corresponding real interval of prime arguments has length \(rY\). The progression is reduced precisely when \((N-rx,Wd)=1\), because \((r,N)=1\). Other classes have no prime arguments of the indicated size. For the absolute coefficients, at primes dividing \(d\) the sum of \(|K_\ell|\) over all \(x\bmod\ell\) is at most two, also when \(\ell\mid s\) since then \(K_\ell=1/(\ell-1)\). The total error is bounded by \(\E(r)\).

We describe the main term prime by prime. At each \(\ell\le Z\), \(r,s\) are units and the class must avoid the three indicated roots; its net density factor is
\[
  (1-\nu_\ell/\ell)(1-1/\ell)^{-2}.
\]
At a prime \(\ell\nmid Wrs\), the local mean of \(K_\ell(N-sx)\) conditioned on \(N-rx\not\equiv0\bmod\ell\) equals \(g_\ell(N(r-s))\). Each form has one root and the two roots coincide exactly when \(\ell\mid N(r-s)\). Thus \(1+g_\ell(N(r-s))\) is the corresponding local factor of \(J_{rs}\).

For \(\ell\mid rs\) outside \(W\), \(\ell\nmid N\). If \(\ell\mid r\), the first prime weight supplies a factor \(\ell/(\ell-1)\) through \(r/\varphi(r)\), and \(x\) is unrestricted at this prime. If \(\ell\mid s\), the second factor \(K_\ell(N-sx)\) is constant \(1/(\ell-1)\). When \(\ell\mid r\), \(\ell\nmid s\), the mean of the second factor is zero; when \(\ell\nmid r\), \(\ell\mid s\), it is \(1/(\ell-1)\); when both are divisible, it is again \(1/(\ell-1)\) with the first prime-weight factor. The completed local product is precisely the factor in \(J_{rs}\) in each case. The tail bound \eqref{eq:tail} applies with these exceptional factors of size \(O(1/\ell)\) and \(m=N(r-s)\ne0\). Also \(r/\varphi(r)\ll1\). Truncation costs \(O(XN^{-\kappa})\) for a sufficiently small fixed \(\kappa>0\).

For \eqref{eq:bb}, expand the two truncated sums, with indices \(d,e\), and average each term over its period \(W\lcm(d,e)\). The discrepancy between the interval sum and its period mean times \(Y\) is at most \(O(Wde(W/\varphi(W))^2)\) for that term. Summing \(d,e\le D\) gives \(O(L^{O(1)}D^4)=O(XN^{-\kappa})\). At \(\ell\le Z\) the local factor is exactly the same as in \eqref{eq:mixed}. At \(\ell\nmid Wrs\), the mean of each single factor \(K_\ell\) over all residues is zero. The mean of their product is \(g_\ell(N(r-s))\), since
\[
 \frac1\ell\sum_{x\bmod\ell}
 K_\ell(N-rx)K_\ell(N-sx)
 =\frac{\ell\one_{\ell\mid N(r-s)}-1}{(\ell-1)^2}.
\]
If \(\ell\mid rs\), each factor whose slope is divisible by \(\ell\) is the constant \(1/(\ell-1)\), and the other, if nonconstant, has mean zero. Thus in the full double expansion the local mean of
\((1+K_\ell(N-rx))(1+K_\ell(N-sx))\) yields the correct factor of \(J_{rs}\), because \(1+K_\ell(n)=\ell\one_{\ell\nmid n}/(\ell-1)\).

This double Euler product is absolutely convergent. Its tail with \(d>D\) or \(e>D\) is bounded by \(D^{-1/4}\) times the absolute Euler product weighted by \((de)^{1/4}\). Away from \(\ell\mid rs\) the only nontrivial average is the joint term, of absolute size \(|g_\ell(N(r-s))|\), weighted by \(\ell^{1/2}\). At the exceptional primes the single terms are \(O(1/\ell)\) and joint terms \(O(1/\ell^2)\) (or zero). The same splitting as in \eqref{eq:tail} bounds the weighted product by \(N^{o(1)}\). This proves \eqref{eq:bb}, after possibly reducing \(\kappa\).
\end{proof}

\begin{lemma}\label{lem:primepairs}
Under Hypothesis \(\UH\),
\begin{equation}\label{eq:truetrue}
 \sum{}^*\theta(N-rx)\theta(N-sx)
 \le YJ_{rs}+O(XJ_{rs}/L+XN^{-\kappa})
\end{equation}
for some fixed \(\kappa>0\), uniformly for distinct \(r,s\in\R\).
\end{lemma}

\begin{proof}
If \(Y<XN^{-\e/2}\), the left side is at most \((Y+1)L^2\), which is \(O(XN^{-\kappa})\) for \(\kappa\) small. Otherwise, separate the classes \(x\bmod W\). Only those for which \(x,N-rx,N-sx\) are all units modulo \(W\) contribute. In such a class take \(x_0\) one step above its largest representative in the intersection. In reverse order the terms are \(x=x_0-Wn\), \(1\le n\le h\), where
\[
 h=Y/W+O(1)\gg N^{1/2+\e/2}/L^2 .
\]
The corresponding forms are
\begin{equation}\label{eq:increasing}
 F_1(n)=N-rx_0+rWn,\qquad F_2(n)=N-sx_0+sWn.
\end{equation}
Their slopes are positive, distinct and comparable by the short-range split. Their determinant has absolute value \(WN|r-s|\), and both forms are primitive since \((rs,N)=1\) and the class is legal modulo \(W\). For primes dividing \(W\) the forms are everywhere nonzero modulo the prime. At every other prime there are at most two roots, and such primes exceed \(Z\). Consequently the pair is admissible.

The intercepts are positive and of order \(N\): the prime arguments lie in \(N-I\), with the possible extension at \(n=0\) of size \(O(RW)=o(N)\). Since \((1-u)/(1-v)\le2\), both forms on \([0,h]\) have values in some common \([B,4B]\). All coefficients of their product are \(O(N^2)\), below \(h^4\) for sufficiently large \(N\). Thus \eqref{eq:uh} applies.

The logarithms of the prime values are \(L+O(1)\); also \(\log h\asymp L\). Hence for each legal class the weighted count is bounded above by \(\Cg(F_1,F_2)h+O(\Cg(F_1,F_2)h/L+L^2)\). The singular series on this class is \((W/\varphi(W))^2\) times the product of the factors of \(J_{rs}\) at \(\ell\nmid W\). This outside product is independent of the class, because \(W\) is invertible there. Summing over the legal classes restores the density of units and the two nonzero conditions simultaneously, giving \(YJ_{rs}\). The rounding discrepancy \(h-Y/W=O(1)\) and the additive \(L^2\) errors summed over \(W\le L^2\) classes cost at most \(L^{O(1)}\); the class singular series itself is \(L^{O(1)}\), by the same exceptional-prime estimate as for \(J_{rs}\). If there are no legal classes, both the starred sum and \(J_{rs}\) are zero. This yields \eqref{eq:truetrue}.
\end{proof}

Combining the two mixed correlations, \eqref{eq:bb}, and \eqref{eq:truetrue}, we have
\begin{equation}\label{eq:EE}
 \sum{}^* E(N-rx)E(N-sx)
 \le O\bigl(XJ_{rs}/L+XN^{-\kappa}+\E(r)+\E(s)\bigr).
\end{equation}
The left side is signed. Its one-sided control will be sufficient.

\section{Averaging the singular series and completing the proof}

\begin{lemma}\label{lem:sing}
Uniformly in the short-factor sets above,
\begin{equation}\label{eq:singpoint}
 J_{rs}\ll_\delta\frac{\sigma^2}{\log Z}
       \prod_{\substack{\ell\mid r-s\\\ell>2}}(1+C/\ell)
 \qquad (r\ne s),
\end{equation}
for an absolute constant \(C\), and
\begin{equation}\label{eq:singavg}
 \sum_{\substack{r,s\in\R\\r\ne s}}J_{rs}
 \ll_\delta\frac{\sigma^2H^2}{\log Z}.
\end{equation}
\end{lemma}

\begin{proof}
For \(\ell\le Z\), both slopes are units. If \(\ell\mid N\), the two roots and zero coincide, so the ratio of the local factor of \(J_{rs}\) to the square of that of \(\sigma\) is \(1-1/\ell\). If \(\ell\nmid N\) and \(\ell\nmid r-s\), all three forbidden roots are distinct, and the ratio is \(1-1/\ell+O(\ell^{-2})\). When \(\ell\mid r-s\), a factor \(1+C/\ell\) suffices to account for the repeated root. At \(\ell>Z\), outside the divisors of \(Nrs(r-s)\), the ratio is \(1+O(\ell^{-2})\); at primes dividing \(N\) it is at most one. Primes dividing \(rs\) are greater than \(N^\delta\) and contribute a bounded product; repeated roots again cost at most a factor \(1+C/\ell\). Taking the product and using Mertens' estimate for \(\prod_{\ell\le Z}(1-1/\ell)\) proves \eqref{eq:singpoint}; if any local factor vanishes, the bound is immediate.

To sum \eqref{eq:singpoint}, expand its last product as a divisor sum with weights \(\mu^2(d)C^{\omega(d)}/d\) (including all \(d\) only enlarges the sum). For \(d\le N^{\delta/10}\) and fixed \(r\in\R\), the congruence \(s\equiv r\bmod d\) is reduced since \(r\) is \(N^\delta\)-rough. Sieve the progression parameter on an interval of length \(O(R/d)\), excluding one class for each prime up to \(N^{\delta/100}\) not dividing \(d\). The product estimate \eqref{eq:sieve} gives
\[
 \#\{s\in\R:s\equiv r\bmod d\}\ll_\delta
       \frac{R}{\varphi(d)L}.
\]
The sieve level satisfies the required inequality since \(R\gg N^a\) and \(\delta<a/10\); its remainder is absorbed. Now \(\sum_{d\ge1}\mu^2(d)C^{\omega(d)}/(d\varphi(d))<\infty\), and \(|\R|\ll_\delta H\). For \(d>N^{\delta/10}\), for each distinct pair the tail is bounded by
\[
 N^{-\delta/10}(1+C)^{\omega(|r-s|)}=N^{-\delta/10+o(1)}.
\]
This proves \eqref{eq:singavg}.
\end{proof}

For arbitrary weights \(0\le b_r\le1\), let \(J_X\) be a common real interval of length \(O(X)\) containing all \(I_r\), and put
\[
 V=\sum_{\substack{x\in J_X\\(x,W)=1}}
 \left|\sum_{r\in\R}b_r\one_{I_r}(x)E(N-rx)\right|^2.
\]
The expansion is real, and the coefficient \(b_rb_s\) of every off-diagonal correlation is nonnegative. By the trivial bound \(|E|\ll N^{d_0+o(1)}\), the diagonal contributes \(O(HXN^{2d_0+o(1)})\). By \eqref{eq:EE}, \eqref{eq:errsum} and \eqref{eq:singavg}, the full square is bounded by
\[
 V\ll HXN^{2d_0+o(1)}
       +\frac{\sigma^2 XH^2}{L\log Z}
       +H^2 XN^{-\kappa}+HNL^{-A}.
\]
Dividing by \(\sigma^2 XH^2/L\), the first term tends to zero by \(R\gg N^a\) and \(2d_0<a\); the second and third tend to zero; the fourth is \(O(L^{2-A})\) using \(XH=N/L\). Taking \(A>3\), we obtain
\begin{equation}\label{eq:second}
 V=o_{\delta,\e}(\sigma^2 XH^2/L)
\end{equation}
uniformly in all the blocks and all the indicated weights.

We return to \eqref{eq:target}. In the blocks with \(r=t\), split \(w(r)\) into positive and negative parts and normalize each by its fixed bound on \(\T\). The long variable \(x=q\) is supported on \(O(X/L)\) primes, with weight \(\theta(q)/L\) bounded. In the blocks with \(r=q\), take \(b_r=\log r/L\), and the long variable \(x=t\) has bounded signed weight \(w(t)\) supported on \(O_\delta(X/L)\) rough numbers. The long variable in both cases is coprime to \(W\). By Cauchy--Schwarz and \eqref{eq:second}, the absolute contribution of each block (treating the two signs separately where required) is
\[
 \ll_{\delta,f} L\sqrt{X/L}\,\sqrt{V}
   =o_{\delta,\e}(\sigma XH)
   =o_{\delta,\e}(\sigma N/L).
\]
There are \(O(L)\) blocks, including the bounded short-range subdivisions. This proves \eqref{eq:target}. Returning to \eqref{eq:isolate},
\[
 \limsup_{\substack{N\to\infty\\2\mid N}}|1-F_1|
 \le C_f\delta+C_{\delta,f}\e .
\]
First let \(\e\downarrow0\), then \(\delta\downarrow0\). We conclude \(F_1\to1\). On the fixed interval \(I\) both prime logarithms are \(L+O(1)\); consequently
\[
 \#\{(p,q):p+q=N,\ p,q\text{ prime},\ q\in I\}
 \sim \frac{\sigma(v-u)N}{L^2}.
\]
The same statement holds with \(p\in I\) by exchange of the ordered variables. Partitioning a general fixed interior interval into finitely many intervals with \((1-u)/(1-v)\le2\) proves the first assertion of Theorem~\ref{thm:main}; the finitely many partition endpoints affect at most finitely many ordered pairs.

Finally fix \(0<\eta<1/2\). For the interval \(q\le\eta N\), discard \(q\le N^{1/10}\), which contributes at most \(N^{1/10}\) representations. For the remaining \(q\), sieve \(q,N-q\) up to \(z=N^{1/100}\) using \eqref{eq:sieve} with \(M=N\) and interval length at most \(\eta N\). Neither prime can be at most \(z\), and the local product is \(\ll \sigma/L^2\), since there is one forbidden root at primes dividing \(N\) and two elsewhere. The resulting bound is \(O(\eta\sigma N/L^2)+O(N^{1/3+o(1)})\) with an absolute constant. The same holds for \(q\ge(1-\eta)N\) by symmetry. The interior interval \((\eta N,(1-\eta)N)\) contributes asymptotically \((1-2\eta)\sigma N/L^2\), whence letting \(\eta\downarrow0\) proves the second assertion and finishes the proof of Theorem~\ref{thm:main}.

\section*{Acknowledgments}

The author participated in the intellectual work of this research, principally by selecting the overall direction and guiding many of the important subsequent choices of research direction. Artificial intelligence systems carried out a substantial part of the mathematical exploration, the development of the detailed arguments, and the preparation of the manuscript.

\end{document}